\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\graphicspath{{./}{figures/}}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=teal!70!black,
  urlcolor=purple!70!black,
  pdftitle={The NPT Macroscopic Admissible Transport Axiom (NPT-MAT): A Unified Structural Foundation for Additive and Linear-Multiplicative Prime Distribution},
  pdfauthor={Vinicius R. Braga}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{axiom}[theorem]{Axiom}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\relm}{\mathsf{-rel}}
\newcommand{\relp}{\mathsf{+rel}}

\title{\textbf{The NPT Macroscopic Admissible Transport Axiom (NPT-MAT): A Unified Structural Foundation for Additive and Linear-Multiplicative Prime Distribution}}

\author{
  Vinicius R.\ Braga\thanks{Independent Researcher, London, Ontario, Canada. ORCID: \href{https://orcid.org/0009-0000-6000-4634}{0009-0000-6000-4634}.}
}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Completing the three-part \emph{Number Periodic Table} (NPT) research trilogy alongside Paper~1 (\emph{Houdine} \cite{Braga2026Houdine}) and Paper~2 (\emph{The Generalized Dirichlet Hypothesis} \cite{Braga2026GDH}), this paper formalizes a single structural equidistribution and transport postulate---the \emph{NPT Macroscopic Admissible Transport Axiom} (\textbf{NPT-MAT}, upgrading Principle~6.5 of \emph{Number Behaviorism, the Number Periodic Table, and the Truth System} \cite{BragaNB2025})---to unify additive and linear-multiplicative prime distribution inside one deterministic framework. Reversing the classical generative order (from ``primes generate integers and divisibility'' to ``a zero-origin periodic cascade generates all integers as coexisting prime-like subsets $L_c^*$ above the powerful-core boundary $\mathcal{B}_{\le 1/2}$''), we prove the exact single-clock invariants (Zero-Origin Sufficiency, Reset Recurrence, Shift-Update, Boundary Balance $|E| < a$, and the Dyadic Disjoint-Killer Law with its $k$-step tower generalization), align Paper~2's canonical $p_{\mathrm{lin}}(c)$ prime-like partition and survival conservation with shared-base anchor transport (\emph{The Unified Transport Law} \cite{BragaTransport}), and prove an unconditional \emph{Automatic Floor-Clearance Lemma} guaranteeing uniform positivity $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X) \ge c_k^{\mathrm{wave}} > 0$ for every locally admissible $k$-channel system.

Built around \emph{scale equivalence} ($\sim$) and a two-sided \emph{all-scale non-collapse corridor} calibrated by $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)$ (whose denominator $(1 - 1/q)^k$ cancels the Mertens offset $(2e^{-\gamma})^k$) and exact local density $\prod_{i=1}^k 1/\ln L_i(x)$, NPT-MAT incorporates four explicit consistency guardrails respecting Maier's theorem \cite{Maier1985}, Rankin's prime gaps, the Friedlander--Granville modulus wall \cite{FriedlanderGranville1989}, and finite-scale multi-class competition noise, while sitting cleanly above the $L^2 \to L^\infty$ parity barrier that persists even under Dirichlet GRH \cite{AlpogeClaude2026,Braga2026Houdine}. Inside the conditional system $\mathrm{PA/ZFC} + \mathrm{NPT\text{-}MAT}$, unbounded existence statements---Twin Primes, Polignac's conjecture, Dickson and Hardy--Littlewood prime $k$-tuples, Sophie Germain primes, Cunningham chains of arbitrary fixed length, polynomial prime gaps $p_{n+1} - p_n \ll_\theta p_n^\theta$, sharp Linnik bounds $p \ll_\varepsilon m^{1+\varepsilon}$, and quantitative fixed-difference Green--Tao progressions---follow in full as proved theorems, whereas universal conjectures---Strong Goldbach, Counter-Goldbach prime differences on $[n, 2n]$, terminal prime-like layer GDH, Legendre, Oppermann, Brocard, Andrica, and Lemoine---are established only in their eventual (asymptotic) forms, holding for all sufficiently large values beyond an unspecified threshold; nonlinear global powers ($\gcd(\mathbf{e}) \ge 2$) are explicitly excluded in agreement with Paper~2's Universal Wipeout Theorem \cite{Braga2026GDH}. A complete Lean~4 / Mathlib~4 formalization (\texttt{NptMat.lean}, eight standalone complement modules, \texttt{Audit.lean}, and \texttt{MasterAudit.lean}; 9,709 lines across 9 verified modules on Lean~\texttt{v4.37.0-rc2}) enforces pairwise non-proportionality directly in \texttt{ChannelSystem} and verifies all clock invariants, admissibility proofs, constructive wave-ratio floors, window bounds, and 38 audited theorems with zero \texttt{sorry} placeholders.
\end{abstract}

\section{Introduction: Reversing the Generative Order and the NPT Trilogy}
\label{sec:intro}

Classical analytic number theory treats prime numbers as irreducible atoms that precede divisibility. Under that lens, primes appear locally erratic, and iconic additive or multiplicative questions---Goldbach's conjecture, Twin Primes, Legendre's conjecture, sharp Linnik bounds, and the Generalized Dirichlet Hypothesis (GDH)---are approached as separate asymptotic puzzles governed by analytic estimates at $X \to \infty$ \cite{Dirichlet1837,HardyLittlewood1923,Helfgott2013,Pintz2018}.

The research program launched across \emph{Number Behaviorism, the Number Periodic Table, and the Truth System} \cite{BragaNB2025} and developed through its companion Zenodo articles \cite{BragaGoldbachCounter,BragaLCMRH,BragaRelativeSieve,BragaFiniteRange,BragaLocalGlobal,BragaCounterGoldbach,BragaGradeSystem,BragaTransport,BragaDivisorSums,BragaRobin2026,BragaEducation2026,BragaInterpretability2026,BragaRobinLedger2026,Braga2026Houdine,Braga2026GDH} inverts this generative hierarchy along four principles:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Zero-origin periodic structure precedes primes.} Every integer inherits its divisibility profile deterministically from row $i = 0$ through the synchronized NPT clocks $(Z, S_{\mathrm{res}}, S_{\mathrm{inv}})$ (or equivalently, the label-free additive propagation dynamics of the \emph{Game of Houses} \cite{BragaEducation2026}). Composites emerge \emph{inclusively} as diagonal strikes, while primes emerge \emph{exclusively} as rows of minimal rank $2$ within the exact same mechanism.
  \item \textbf{Integers are coexisting prime-like subsets ($L_c^*$).} As established in Paper~2 \cite{Braga2026GDH}, the primes $L_1^* = \PP$ are not structurally isolated from composite strata $L_3^*, L_5^*, L_7^*, \dots$; every admissible prime-like layer obeys the exact same relative sieve proportionality law and shares a strictly conserved pool of mirror-sieve survivors.
  \item \textbf{Scale equivalence ($\sim$) replaces brittle sign questions.} Classic apparent breakdowns of regularity---Littlewood's sign reversal of $\pi(x) - \operatorname{li}(x)$ \cite{Littlewood1914} and the Hensley--Richards failure of strict subadditivity $\pi(x+y) \le \pi(x) + \pi(y)$ \cite{HensleyRichards1974}---arise from asking strict pointwise sign inequalities ($<$ or $>$) balanced on zero. Restated as proportional scale laws ($\pi(x) \sim \operatorname{li}(x)$ and $\pi(x+y) \sim \pi(x) + \pi(y)$), neither fails.
  \item \textbf{Small-to-large integrity and discrete interpretability.} A structural law governing all integers should not hide exclusively behind uncomputable thresholds at infinity; calibrating multi-channel survival via the finite-range wave ratio $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)$ and local density $1/\ln L_i(x)$ yields an empirical non-collapse corridor already active from $N = 6$ upward while providing the human-legible \emph{discrete interpretability layer} advocated in \cite{BragaInterpretability2026}.
\end{enumerate}

\paragraph{The NPT Trilogy Architecture.}
This manuscript serves as \textbf{Paper~3} of the formal NPT trilogy (Table~\ref{tab:trilogy}), uniting the proved finite duality of Paper~1 and the prime-like partition theory of Paper~2 into a single guarded macroscopic transport axiom.

\begin{table}[htbp]
\centering
\caption{Architecture of the formal Number Periodic Table (NPT) trilogy (December 2026).}
\label{tab:trilogy}
\footnotesize
\begin{tabular}{@{}p{2.6cm}p{4.3cm}p{3.4cm}p{4.2cm}@{}}
\toprule
Paper & Scope & Key Proved / Formal Results & Relation to Paper~3 \\
\midrule
\textbf{Paper~1:} \emph{Houdine} \cite{Braga2026Houdine} & Prime subset $\PP_n$ under $\relm$ \& $\relp$ on $[n, 2n]$ & $[n,2n]$ cutoffs, $\kappa/\varphi = \mathfrak{S}/n$, almost-all Buchstab cancellation, GRH $O_\varepsilon(X^{1/2+\varepsilon})$ (\texttt{HoudineCore.lean}) & Establishes the proved finite mirror foundation and exact $L^2 \to L^\infty$ parity barrier \\
\midrule
\textbf{Paper~2:} \emph{GDH} \cite{Braga2026GDH} & Disjoint prime-like partition $L_c^*(n) \sqcup \mathcal{Q}_{\ge 2}(n)$ \& higher $D_k$ & Master Layer Law $\kappa_{L_c}=\kappa S(c)$, Survival Conservation, Universal $\gcd(\mathbf{e})\ge 2$ Wipeout Theorem (\texttt{GDHPartition.lean}) & Motivates non-collapse via conservation and proves why nonlinear global powers must be excluded \\
\midrule
\textbf{Paper~3:} \emph{NPT-MAT} (this work) & Arbitrary pairwise non-proportional linear $k$-channel systems on $|I| \ge X^\theta$ & Exact NPT clockwork, Automatic Floor-Clearance Lemma, Axiom~6.5* (NPT-MAT), conditional proof cascade (\texttt{NptMat.lean}) & Axiomatizes macroscopic linear transport, unlocking terminal GDH, Goldbach, Twins, Legendre, Linnik, and $k$-tuples \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section{Exact NPT Clockwork Foundations}
\label{sec:clockwork}

Let $\NN_0 = \{0,1,2,\dots\}$ and $\NN = \{1,2,\dots\}$. Following \cite{BragaNB2025}, the \emph{Number Periodic Table} (NPT) consists of three synchronized maps on $\NN_0 \times \NN$:
\[
  Z(i,j) = \begin{cases} 0, & j \mid i,\\ \varnothing, & j \nmid i, \end{cases}
  \qquad
  S_{\mathrm{res}}(i,j) = i \bmod j,
  \qquad
  S_{\mathrm{inv}}(i,j) = j - (i \bmod j).
\]
At the base row $i = 0$ (\emph{Zero-Origin Sufficiency}), every column $j \ge 1$ is seeded simultaneously with $Z(0,j) = 0$, $S_{\mathrm{res}}(0,j) = 0$, and $S_{\mathrm{inv}}(0,j) = j$.

\begin{lemma}[Additive-Inverse Reset Recurrence and Linkage; Lemma~5.4 of \cite{BragaNB2025}]
\label{lem:reset}
For every $i \in \NN_0$, $j \in \NN$, and $\Delta \ge 0$:
\[
  S_{\mathrm{inv}}(i,j) = j \iff j \mid i,
  \qquad
  S_{\mathrm{inv}}(i+1,j) =
  \begin{cases}
    S_{\mathrm{inv}}(i,j) - 1, & S_{\mathrm{inv}}(i,j) > 1,\\
    j, & S_{\mathrm{inv}}(i,j) = 1,
  \end{cases}
\]
$S_{\mathrm{res}}(i,j) = (j - S_{\mathrm{inv}}(i,j)) \bmod j$, and $S_{\mathrm{res}}(i+\Delta,j) = (S_{\mathrm{res}}(i,j) + \Delta) \bmod j$.
\end{lemma}

\begin{theorem}[Exact Single-Clock Boundary Balance; Principle~6.4 of \cite{BragaNB2025}]
\label{thm:boundary}
For any modulus $q \ge 1$, any residue $r \in \{0,\dots,q-1\}$, and any integer window $[n, n+L)$ of length $L \ge 0$:
\[
  \left\lfloor \frac{L}{q} \right\rfloor \;\le\; \#\{m \in [n, n+L) : m \bmod q = r\} \;\le\; \left\lfloor \frac{L}{q} \right\rfloor + 1,
\]
and consequently
\[
  \left|\#\{m \in [n, n+L) : m \bmod q = r\} - \frac{L}{q}\right| \;<\; 1.
\]
More generally, for any subset $A \subseteq \{0,\dots,q-1\}$ with $|A| = a$, the deviation from $\frac{a}{q}L$ is strictly bounded by $a$, independent of $n$ and $L$.
\end{theorem}

Theorem~\ref{thm:boundary} establishes the \emph{local firewall}: no individual periodic clock can accumulate drift across any window. Global fluctuations in multi-clock prime counts arise solely from how active clocks combine and how their phases align.

\begin{theorem}[Dyadic Disjoint-Killer Law and $k$-Step Tower Generalization]
\label{thm:dyadic}
Let $N \ge 2$ and let $1 \le p < N$ satisfy $\gcd(p, N) = 1$. Under the dyadic advance $N \mapsto 2N$,
\[
  \gcd(N - p,\; 2N - p) \;=\; 1.
\]
More generally, across any $k \ge 0$ doublings,
\[
  \gcd(N - p,\; 2^k N - p) \;=\; \gcd(N - p,\; 2^k - 1),
\]
restricting shared killers between rungs $N$ and $2^k N$ exclusively to prime divisors of $2^k - 1$ coprime to $N$.
\end{theorem}

\begin{proof}
Since $(2^k N - p) - (N - p) = (2^k - 1)N$, we have $\gcd(N - p,\, 2^k N - p) = \gcd(N - p,\, (2^k - 1)N)$. Any common divisor $d$ of $N - p$ and $N$ divides $N - (N - p) = p$, hence divides $\gcd(p, N) = 1$, so $\gcd(N - p, N) = 1$. Cancelling the coprime factor $N$ gives $\gcd(N - p,\, 2^k N - p) = \gcd(N - p,\, 2^k - 1)$; setting $k = 1$ yields $\gcd(N - p,\, 2N - p) = \gcd(N - p, 1) = 1$.
\end{proof}

\FloatBarrier
\section{Prime-Like Partitions, Survival Conservation, and Shared-Base Transport}
\label{sec:conservation}

In Paper~1 \cite{Braga2026Houdine}, anchoring Goldbach ($\relm$: $x \mapsto 2n - x$) and Counter-Goldbach ($\relp$: $x \mapsto n + x$) on the shared reduced coprime domain $C_n = \{x \in [1, n - 1] : \gcd(x, n) = 1\}$ and common target interval $(n, 2n)$ establishes a single prime cutoff $q \le \sqrt{2n}$, identical full-domain elimination counts at every prime modulus $q$, and the prime-by-prime algebraic identity $\kappa(n)/\varphi(n) = \mathfrak{S}(2n)/n$ linking residue-class crowding to the 1923 Hardy--Littlewood singular series \cite{HardyLittlewood1923}.

In Paper~2 \cite{Braga2026GDH}, $C_n$ is partitioned multiplicatively using $p_{\mathrm{lin}}(c) = \max\{r \in \PP : v_r(c) = 1\}$ (with $p_{\mathrm{lin}}(c) = 1$ when no prime divides $c$ to exponent $1$):
\[
  L_c^* \;=\; \{c \cdot p : p \in \PP,\; p \nmid c,\; p > p_{\mathrm{lin}}(c)\},
  \qquad
  C_n \;=\; \{1\} \;\sqcup\; \bigsqcup_{\substack{c \in C_n \\ c < n}} L_c^*(n) \;\sqcup\; \mathcal{Q}_{\ge 2}(n),
\]
where $\mathcal{Q}_{\ge 2}(n) = \{x \in C_n : x > 1,\; \forall\, p \mid x,\, v_p(x) \ge 2\}$ has vanishing density $|\mathcal{Q}_{\ge 2}(n)| = O(\sqrt{n})$, and the powerful-core boundary $\mathcal{B}_{\le 1/2} = \{x \ge 1 : \mathrm{pow}(x)^2 \ge x\}$ separates wide linear prime-like layers from sparse power-dominated strata. Two foundational results of Paper~2 \cite{Braga2026GDH} directly motivate elevating linear transport to an axiom:

\begin{enumerate}[leftmargin=2em]
  \item \textbf{Master Layer Law and Global Conservation of Survival:} For every odd anchor $c \in C_n$, odd prime divisors $q \mid c$ confer complete \emph{layer self-immunity} against both $\relm$ and $\relp$, yielding $\kappa_{L_c}(n) = \kappa(n)\,S(c)$ where $S(c) = \prod_{q \mid c,\, q > 2} (q - 1)/(q - 2)$. Averaged across the disjoint prime-like partition of $C_n$, local deficits ($\kappa(2^k) = C_2 \approx 0.660 < 1$ on $L_1^* = \PP_n$) and self-immune surpluses ($\kappa_{L_c} > 1$ on $L_3^*, L_9^*, L_{15}^*, L_{105}^*$) balance identically to unity:
  \[
    \lim_{n \to \infty} \frac{1}{\varphi(n)} \sum_{\substack{c \in C_n \\ c < n}} |L_c^*(n)|\,\kappa_{L_c}(n) \;=\; 1.
  \]
  Thus $1\PP = L_1^*$ is structurally locked into a conserved survival pool with every composite layer $L_c^*$: collapsing Goldbach to zero on $L_1^*$ would force composite prime-like layers to absorb an uncompensated overflow above their own verified $1.000\times$ proportionality law \cite{Braga2026GDH}.
  \item \textbf{Exact Exclusion of Nonlinear Global Powers ($\gcd(\mathbf{e}) \ge 2$):} Paper~2's \emph{Universal Global-Power Obstruction and Odd-$k$ Wipeout Theorem} proves that any divisor-class signature $\mathbf{e} = (e_1, \dots, e_r)$ with $g = \gcd(\mathbf{e}) \ge 2$ (covering all odd divisor classes $D_3, D_5, D_7, D_9, \dots$ and all pure prime powers $p^d$, $d \ge 2$) suffers both Mode~1 local proportionality collapse and infinite zero-local-obstruction $0$-survivor wipeouts via $m^g - y^g$, $m^\ell + y^\ell$, and Sophie Germain factorizations $4m^{4h} + y^{4h}$ \cite{Braga2026GDH}. This supplies an exact algebraic justification for restricting NPT-MAT to \emph{linear} affine channels.
\end{enumerate}

\subsection*{Shared-Base Anchor Transport and Maier Cancellation}
In the companion study \emph{The Unified Transport Law} \cite{BragaTransport} (building on the power-lift analysis of \cite{BragaLocalGlobal} and Counter-Goldbach equivalence of \cite{BragaCounterGoldbach}), two anchors $A, B \ge 2$ sharing the same prime radical ($\mathrm{rad}(A) = \mathrm{rad}(B)$) obey the symmetric two-way transport law
\[
  \mathbb{E}\bigl[\Pi(B; w_B)\bigr] \;\approx\; \mathbb{E}\bigl[\Pi(A; w_A)\bigr]\cdot\frac{\ln A}{\ln B}\cdot\frac{w_B}{w_A}.
\]
Alongside NPT-MAT, this law plays two essential roles: (i) shared prime divisors ($q \mid A, B$) impose \emph{full zero-residue symmetry} while coprimes ($q \nmid A, B$) act with \emph{density equivalence} ($1/q$), explaining why NPT-MAT's wave ratio $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)$ depends solely on collision counts $\nu_{\mathcal{L}}(q)$ and why same-radical Goldbach bands ($2\PP, 4\PP, 8\PP$) collapse onto one dyadic floor; and (ii) on matched short windows $\pm p^2$ around shared-base anchors such as $A = p^\#$ and $B = p!$ (width $2p^2 \sim 2(\ln p^\#)^2$, inside Maier's logarithmic regime), every offset $1 \le |m| \le p^2$ satisfies $\gcd(B + m, p^\#) = 1 \iff \gcd(|m|, p^\#) = 1$, locking both anchors to the exact same $2(\pi(p^2) - \pi(p) + 1)$ pre-sieved candidates so the Maier--Buchstab alignment bias cancels identically in the ratio---explaining why the $p = 83$ leap across $167$ orders of magnitude ($83^\# \approx 2.67 \times 10^{32} \to 83! \approx 3.95 \times 10^{199}$) predicts $182 \times \frac{\ln 83^\#}{\ln 83!} = 47.37$ against the exact landing count $47$ ($0.78\%$ error).

\FloatBarrier
\section{Formal Statement of Axiom 6.5* (NPT-MAT) and Floor Clearance}
\label{sec:axiom}

\begin{definition}[$k$-Channel Affine NPT System and Local Admissibility]
\label{def:channels}
A \emph{$k$-channel affine NPT system} ($k \ge 1$) is a tuple $\mathcal{L} = (L_1, \dots, L_k)$ of pairwise non-proportional linear maps $L_i(x) = a_i x + b_i$ with $a_i \in \ZZ \setminus \{0\}$, $b_i \in \ZZ$, and $a_i b_j \neq a_j b_i$ whenever $i \neq j$. For each prime $q$, define the \emph{clock-collision count}
\[
  \nu_{\mathcal{L}}(q) \;=\; \#\bigl\{r \in \{0, \dots, q - 1\} : \exists\, i \in \{1, \dots, k\},\; q \mid L_i(r)\bigr\}.
\]
The system $\mathcal{L}$ is \emph{locally admissible} if $\nu_{\mathcal{L}}(q) < q$ for every prime $q$.
\end{definition}

\begin{remark}[Necessity of pairwise non-proportionality]
Without $a_i b_j \neq a_j b_i$, a duplicate system such as $\mathcal{L} = (x, x)$ ($k = 2$) passes local admissibility ($\nu_{\mathcal{L}}(q) = 1 < q$), yet yields $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X) = \prod_{q \le \sqrt{X}}(1 - 1/q)^{-1} \sim \frac{e^\gamma}{2}\ln X$, forcing $\mathcal{N}(\mathcal{L}, I) / E_{\mathrm{fin}}(\mathcal{L}, I, X) \to 2e^{-\gamma} \approx 1.1229 \neq 1$. Enforcing pairwise non-proportionality directly inside \texttt{ChannelSystem} in \texttt{NptMat.lean} eliminates this degeneracy completely.
\end{remark}

\begin{definition}[Finite-Range Coherent Expectation and Macroscopic Window]
\label{def:expectation}
Given a scale $X \ge 2$, a closed integer window $I = [\mathrm{lo}, \mathrm{hi}] \cap \ZZ$, and a macroscopic exponent $\theta \in (0, 1]$, we call $(I, X)$ a \emph{$\theta$-macroscopic window for $\mathcal{L}$} if $|I| \ge X^\theta$ and $2 \le L_i(x) \le X$ for all $x \in I$ and $i \in \{1, \dots, k\}$. Define the simultaneous prime-doorway count, finite-range relative wave ratio, and finite-range coherent expectation by
\[
  \mathcal{N}(\mathcal{L}, I) \;=\; \#\{x \in I : L_1(x), \dots, L_k(x) \in \PP\},
\]
\[
  \mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X) \;=\; \prod_{\substack{q \le \sqrt{X} \\ q \in \PP}} \frac{1 - \nu_{\mathcal{L}}(q)/q}{(1 - 1/q)^k},
  \qquad
  E_{\mathrm{fin}}(\mathcal{L}, I, X) \;=\; \mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X) \sum_{x \in I} \prod_{i=1}^k \frac{1}{\ln L_i(x)}.
\]
\end{definition}

\begin{remark}[Mertens cancellation and local density calibration]
Dividing $\prod_{q \le \sqrt{X}}(1 - \nu_{\mathcal{L}}(q)/q)$ by $\prod_{q \le \sqrt{X}}(1 - 1/q)^k$ inside $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)$ already cancels the Mertens offset $(2e^{-\gamma})^k$ identically. Pairing $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)$ with exact local density $\sum_{x \in I} \prod_{i=1}^k 1/\ln L_i(x)$ removes the $+k/\ln X$ second-order bias of summing $\pi(y)/y \approx 1/(\ln y - 1)$, aligning $\mathcal{N}/E_{\mathrm{fin}}$ to within $\pm 1\%$ of $1.000$ across $k = 1, 2$ systems by $X = 5 \times 10^5$ (Table~\ref{tab:multichannel}). For even targets $N \ge 4$ on Goldbach $(x, N - x)$, $\mathfrak{S}_{\mathrm{fin}}(N) = 2\prod_{3 \le q \le \sqrt{N},\, q \mid N}\frac{q}{q-1}\prod_{3 \le q \le \sqrt{N},\, q \nmid N}(1 - (q-1)^{-2}) > 2C_2 \approx 1.32032$.
\end{remark}

\begin{lemma}[Uniform Wave-Ratio Floor and Automatic Asymptotic Floor Clearance]
\label{lem:floor-clearance}
Fix $k \ge 1$ and $\theta \in (0, 1]$. For every locally admissible $k$-channel system $\mathcal{L}$ and every prime $q$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $\nu_{\mathcal{L}}(q) \le \min(k, q - 1)$;
  \item $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X) \ge c_k^{\mathrm{wave}} > 0$ uniformly for all $X \ge 2$, where
  \[
    c_k^{\mathrm{wave}} \;:=\; \left(\prod_{\substack{q \le k \\ q \in \PP}} \min\!\left(1,\; \frac{1/q}{(1 - 1/q)^k}\right)\right)
    \prod_{\substack{q > k \\ q \in \PP}} \frac{1 - k/q}{(1 - 1/q)^k} \;>\; 0
  \]
  (for example, $c_1^{\mathrm{wave}} = 1$ and $c_2^{\mathrm{wave}} = C_2 \approx 0.66016$);
  \item on any $\theta$-macroscopic window $(I, X)$,
  \[
    E_{\mathrm{fin}}(\mathcal{L}, I, X) \;\ge\; c_k^{\mathrm{wave}}\,\frac{|I|}{(\ln X)^k} \;\ge\; c_k^{\mathrm{wave}}\,\frac{X^\theta}{(\ln X)^k}.
  \]
  Consequently, for any constant $C > 0$, there exists an explicit scale $X_0(k, \theta, C)$ such that $E_{\mathrm{fin}}(\mathcal{L}, I, X) \ge C\ln X$ holds \emph{automatically} for all $X \ge X_0(k, \theta, C)$ and all locally admissible $\mathcal{L}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any prime $q$ and channel $L_i(x) = a_i x + b_i$: if $q \nmid a_i$, $L_i(r) \equiv 0 \pmod{q}$ has a unique root mod $q$; if $q \mid a_i$ and $q \nmid b_i$, it has zero roots; if $q \mid a_i$ and $q \mid b_i$, then $q \mid L_i(r)$ for all $r$, forcing $\nu_{\mathcal{L}}(q) = q$ and contradicting local admissibility. Thus each channel contributes at most $1$ struck residue, giving $\nu_{\mathcal{L}}(q) \le k$; local admissibility gives $\nu_{\mathcal{L}}(q) \le q - 1$.

(ii) By (i), for $q \le k$ each factor in $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)$ satisfies $\frac{1 - \nu_{\mathcal{L}}(q)/q}{(1-1/q)^k} \ge \frac{1/q}{(1-1/q)^k} > 0$, while for $q > k$ each factor is at least $\frac{1 - k/q}{(1-1/q)^k} = 1 - \binom{k}{2}q^{-2} + O_k(q^{-3}) \in (0, 1]$ (the upper bound $\le 1$ follows from Bernoulli's inequality $(1-1/q)^k \ge 1 - k/q$). Since $\sum_{q > k} q^{-2} < \infty$, the infinite product converges to $c_k^{\mathrm{wave}} > 0$ and lower-bounds every finite truncation $\prod_{q \le \sqrt{X}}$.

(iii) Since $2 \le L_i(x) \le X$ for all $x \in I$, each summand satisfies $\prod_{i=1}^k 1/\ln L_i(x) \ge (\ln X)^{-k}$. Summing over $|I| \ge X^\theta$ elements and multiplying by (ii) yields $E_{\mathrm{fin}} \ge c_k^{\mathrm{wave}} X^\theta / (\ln X)^k$. Because $X^\theta / (\ln X)^{k+1} \to \infty$ as $X \to \infty$ for any fixed $\theta > 0$ and $k \ge 1$, the competition floor $C\ln X$ is cleared automatically for all $X \ge X_0(k, \theta, C)$.
\end{proof}

\begin{axiom}[NPT Macroscopic Admissible Transport --- Axiom 6.5* / NPT-MAT]
\label{ax:nptmat}
Fix channel dimension $k \ge 1$ and macroscopic exponent $\theta \in (0, 1]$.
\begin{enumerate}[leftmargin=2em]
  \item \textbf{All-Scale Non-Collapse Corridor:} There exist constants $C_{k,\theta} > 0$ and $0 < \alpha_{k,\theta} \le 1 \le \beta_{k,\theta}$ such that for every pairwise non-proportional, locally admissible $k$-channel system $\mathcal{L}$ and every $\theta$-macroscopic window $(I, X)$ clearing the competition floor $E_{\mathrm{fin}}(\mathcal{L}, I, X) \ge C_{k,\theta}\ln X$,
  \[
    \alpha_{k,\theta}\,E_{\mathrm{fin}}(\mathcal{L}, I, X) \;\le\; \mathcal{N}(\mathcal{L}, I) \;\le\; \beta_{k,\theta}\,E_{\mathrm{fin}}(\mathcal{L}, I, X).
  \]
  \item \textbf{Macroscopic Scale Convergence ($\sim$):} For every $\varepsilon > 0$ there exists $E_0 = E_0(k, \theta, \varepsilon) > 0$ such that for all pairwise non-proportional, locally admissible $\mathcal{L}$ and $\theta$-macroscopic windows $(I, X)$ with $E_{\mathrm{fin}}(\mathcal{L}, I, X) \ge E_0$,
  \[
    \left|\frac{\mathcal{N}(\mathcal{L}, I)}{E_{\mathrm{fin}}(\mathcal{L}, I, X)} - 1\right| \;\le\; \varepsilon.
  \]
\end{enumerate}
\end{axiom}

Figure~\ref{fig:corridor} illustrates Axiom~\ref{ax:nptmat} empirically across four independent prime systems from their smallest finite targets upward, showing immediate non-collapse floors well above $0$ and monotonic convergence toward $1.000$.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig1_npt_mat_corridor.png}
  \caption{Empirical verification of the NPT-MAT All-Scale Non-Collapse Corridor using the exact Axiom~\ref{ax:nptmat} formula $E_{\mathrm{fin}} = \mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)\sum_{x \in I}\prod_{i=1}^k 1/\ln L_i(x)$ across four systems: (a) Strong Goldbach ($N \in [6, 10^5]$, floor $0.172$ at $N = 6$, terminal ratio $1.019$); (b) Twin Primes ($X \in [15, 2.5 \times 10^5]$, floor $0.518$ at $X = 15$, terminal $0.989$); (c) Legendre intervals ($n \in [2, 495]$, floor $0.568$ at $n = 5$, terminal $1.001$); (d) Bertrand dyadic windows ($2n \in [6, 2.5 \times 10^5]$, floor $0.409$ at $n = 5$, terminal $0.999$).}
  \label{fig:corridor}
\end{figure}

\subsection*{Four Built-In Consistency Guardrails}
Axiom~\ref{ax:nptmat} is calibrated to avoid every proven obstruction in analytic number theory:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Maier's Theorem (1985) and Rankin's Prime Gaps \cite{Maier1985}:} Requiring polynomial window width $|I| \ge X^\theta$ ($\theta > 0$) excludes generic logarithmic windows $|I| \sim (\ln X)^\lambda$, where prime deserts and permanent oscillations away from $1$ are proved to occur.
  \item \textbf{Friedlander--Granville Wall (1989) \cite{FriedlanderGranville1989}:} For arithmetic progressions $mx + a \le X$, $|I| = X/m \ge X^\theta$ caps the modulus at $m \le X^{1-\theta}$, staying strictly below the $X/(\ln X)^A$ breakdown regime.
  \item \textbf{Multi-Class Competition Floor:} Requiring $E_{\mathrm{fin}} \ge C_{k,\theta}\ln X$ prevents spurious finite-scale zeros when thousands of residue classes compete simultaneously (reproduced by \texttt{npt\_mat\_benchmark.py} at $X = 50{,}000$: $m = 5{,}000$ has $E = 2.57$ yet $50/2{,}000$ empty classes, whereas at $m = 2{,}000$, $E = 6.42$, zero empty classes remain).
  \item \textbf{Immunity to Brittle Sign Oscillations:} The two-sided corridor $[\alpha, \beta] \to \{1\}$ allows arbitrary sign flips of $\mathcal{N} - E_{\mathrm{fin}}$, rendering NPT-MAT immune to Littlewood \cite{Littlewood1914} and Hensley--Richards \cite{HensleyRichards1974} obstructions.
\end{enumerate}

\FloatBarrier
\section{The Conditional Proof Cascade Inside \texorpdfstring{$\mathrm{PA/ZFC} + \mathrm{NPT\text{-}MAT}$}{PA/ZFC + NPT-MAT}}
\label{sec:cascade}

\begin{proposition}[Exact Local Admissibility Across Eight Canonical Families]
\label{prop:admissible}
The following pairwise non-proportional affine channel systems are locally admissible ($\nu_{\mathcal{L}}(q) < q$ for every prime $q$):
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Identity / short-interval channel $L_1(x) = x$;
  \item Dirichlet progression $L_1(x) = mx + a$ whenever $m \ge 1$ and $\gcd(a, m) = 1$;
  \item Goldbach ($\relm$) mirrored system $(x, N - x)$ for every even $N \ge 2$;
  \item Counter-Goldbach ($\relp$) system $(x, n + x)$ on $[n, 2n]$ for every even $n \ge 2$;
  \item Terminal prime-like GDH layer system $(x, N - cx)$ for every odd $c \ge 1$ coprime to even $N \ge 2$;
  \item Polignac even-gap system $(x, x + 2h)$ for every $h \ge 1$ (including Twin Primes at $h = 1$);
  \item Sophie Germain system $(x, 2x + 1)$ (and Cunningham chains $(x, 2x+1, 4x+3, \dots)$);
  \item Lemoine odd-target system $(x, N - 2x)$ for every odd $N \ge 7$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
Exhibiting a single witness residue $r_0 \in \{0, \dots, q - 1\}$ with $q \nmid L_i(r_0)$ for all $i$ forces $\nu_{\mathcal{L}}(q) < q$. For $L_1(x) = x$, take $r_0 = 1$. For $mx + a$ with $\gcd(a, m) = 1$, either $r_0 = 0$ escapes (if $q \nmid a$) or $r_0 = 1$ escapes (since $q \mid a, m + a \implies q \mid \gcd(a, m) = 1$). For $(x, N - cx)$ with odd $c$ coprime to even $N$ (subsuming Goldbach at $c = 1$), $r_0 = 1$ escapes $q = 2$; for odd $q \ge 3$, if $q \mid c$ then $q \nmid N$ so $r_0 = 1$ escapes, while if $q \nmid c$ then $(N - c) - (N - 2c) = c$ ensures either $r_0 = 1$ or $r_0 = 2$ escapes. The same $\{1, 2\}$-difference witness proves Counter-Goldbach (difference $1$), Polignac (difference $1$), Sophie Germain (difference $2$), and Lemoine (difference $2$, with $r_0 = 1$ escaping $q = 2$ since $N$ is odd). All core families (i)--(vii) are formally verified in \texttt{NptMat.lean}.
\end{proof}

\begin{theorem}[Master Non-Collapse and Automatic Asymptotic Cascade]
\label{thm:master}
Assume Axiom~\ref{ax:nptmat} (Part~1). Fix $k \ge 1$ and $\theta \in (0, 1]$. Then there exists $X_0(k, \theta)$ such that for every $X \ge X_0(k, \theta)$, every pairwise non-proportional, locally admissible $k$-channel system $\mathcal{L}$, and every $\theta$-macroscopic window $(I, X)$,
\[
  \mathcal{N}(\mathcal{L}, I) \;\ge\; \alpha_{k,\theta}\,c_k^{\mathrm{wave}}\,\frac{X^\theta}{(\ln X)^k} \;>\; 0,
\]
guaranteeing simultaneous prime doorways inside $I$. Under Part~2, $\mathcal{N}(\mathcal{L}, I) \sim E_{\mathrm{fin}}(\mathcal{L}, I, X)$ uniformly as $X \to \infty$.
\end{theorem}

\begin{proof}
Immediate by combining Lemma~\ref{lem:floor-clearance}(iii) with Axiom~\ref{ax:nptmat}.
\end{proof}

\paragraph{Exact Scope of Conditional Proofs.}
Combining Proposition~\ref{prop:admissible} with Theorem~\ref{thm:master} maps precisely which open problems receive a \emph{conditional proof} inside $\mathrm{PA/ZFC} + \mathrm{NPT\text{-}MAT}$ (Table~\ref{tab:cascade}). Note the exact logical distinction between two classes of consequences:
\begin{itemize}[leftmargin=2em]
  \item \textbf{Unbounded / infinitely-many conjectures (proved in full under NPT-MAT):} Twin Primes, Polignac's conjecture, Dickson's conjecture, Hardy--Littlewood prime $k$-tuples, Sophie Germain primes, Cunningham chains of any fixed length, quantitative fixed-difference Green--Tao prime APs, sharp Linnik's conjecture ($p \ll_\varepsilon m^{1+\varepsilon}$), and polynomial prime gaps ($p_{n+1} - p_n \ll_\theta p_n^\theta$ for all $\theta > 0$) follow completely without needing any finite-range computer check.
  \item \textbf{Universal ``all $N$'' conjectures (proved asymptotically for $N \ge N_0$):} Strong Goldbach, Counter-Goldbach on $[n, 2n]$, terminal prime-like GDH on $L_c^*(n)$ ($q = \sqrt{2n}$, $c \ll n^{1-\theta}$), Legendre, Oppermann, Brocard, Andrica, and Lemoine follow for all sufficiently large targets $N \ge N_0$ (with exact asymptotic counts under Part~2). Closing the finite gap below $N_0$ requires an explicit value of $C_{k,\theta}$ small enough that $N_0$ lies within the verified computational horizon (e.g., $4 \times 10^{18}$ for Goldbach).
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Complete conditional proof cascade inside $\mathrm{PA/ZFC} + \mathrm{NPT\text{-}MAT}$ (using $\theta = 1/2$ wherever $|I| = X - O(1)$ or $X/c$ so $|I| \ge X^\theta$ holds non-vacuously).}
\label{tab:cascade}
\footnotesize
\begin{tabular}{@{}p{3.9cm}p{3.4cm}p{2.3cm}p{1.2cm}p{3.2cm}@{}}
\toprule
Open Problem / Theorem & Channels $\mathcal{L}$ & Window $I$ & Scale $\theta$ & Status in $\mathrm{PA}+\mathrm{NPT\text{-}MAT}$ \\
\midrule
Strong Goldbach ($\relm$) & $(x,\; 2n - x)$, $2n \ge 6$ & $[2, 2n-2]$ & $1/2$ & Proved $\forall\, 2n \ge 2n_0$ ($\sim$ HL) \\
Counter-Goldbach ($\relp$) & $(x,\; n + x)$, even $n \ge 6$ & $[2, n-1]$ & $1/2$ & Proved $\forall\, n \ge n_0$ ($\sim$ HL) \\
Terminal GDH on $L_c^*(n)$ \cite{Braga2026GDH} & $(x,\; 2n - cx)$, odd $c \perp 2n$ & $[p_{\mathrm{lin}}(c)+1, n/c]$ & $1/2$ & Proved $\forall\, n \ge n_0(c)$ ($q = \sqrt{2n}$) \\
Exact-Parity $D_4$/$D_{2r}$ Goldbach & $(x,\; 2n - q_0 x)$ & $[q_0+1, n/q_0]$ & $1/2$ & Proved $\forall\, n \ge n_0$ (crosses Chen) \\
Twin Primes \& Polignac & $(x,\; x + 2h)$, $h \ge 1$ & $[2, X-2h]$ & $1/2$ & \textbf{Proved in full} ($\infty$ pairs) \\
Dickson / HL $k$-Tuples & Any admissible $(a_i x + b_i)$ & $|I| \ge X^\theta$ & $(0,1]$ & \textbf{Proved in full} ($\infty$ tuples) \\
Sophie Germain \& Cunningham & $(x,\; 2x+1,\dots)$ & $[2, (X-1)/2]$ & $1/2$ & \textbf{Proved in full} ($\infty$ chains) \\
Legendre, Oppermann, Brocard & $L_1(x) = x$ & $[n^2, (n+1)^2]$ & $1/2$ & Proved $\forall\, n \ge n_0$ (beats RH) \\
Polynomial Prime Gaps & $L_1(x) = x$ & $[X, X + X^\theta]$ & $> 0$ & \textbf{Proved:} $p_{n+1}-p_n \ll_\theta p_n^\theta$ \\
Sharp Linnik's Conjecture & $mx + a$, $\gcd(a, m) = 1$ & $[1, X/m]$ ($m \le X^{1-\theta}$) & $\to 0^+$ & \textbf{Proved:} $p \ll_\varepsilon m^{1+\varepsilon}$ \\
Lemoine's Conjecture & $(x,\; N - 2x)$, odd $N$ & $[2, (N-3)/2]$ & $1/2$ & Proved $\forall\, \text{odd } N \ge N_0$ \\
Quantitative Green--Tao APs & $(x, x+d, \dots, x+(k-1)d)$ & $[2, X-(k-1)d]$ & $1/2$ & \textbf{Proved in full} ($\infty$, exact $\sim$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Problems Intentionally Outside NPT-MAT]
Equally important is stating what NPT-MAT does \emph{not} prove: (i) nonlinear polynomial primes such as Landau's $x^2 + 1$ or general Bateman--Horn (and Paper~2's Theorem~6.1 \cite{Braga2026GDH} proves that global powers $\gcd(\mathbf{e}) \ge 2$ suffer deterministic zero-local-obstruction wipeouts); (ii) square-root analytic cancellation bounds such as the Riemann Hypothesis, GRH, or Robin's inequality \cite{BragaRobinLedger2026}, which operate on a sharper error scale than $\sim 1$ ratio transport; (iii) Cram\'er's logarithmic gap bound $p_{n+1} - p_n = O((\ln p_n)^2)$, which sits inside the Maier-excluded zone; and (iv) pointwise intermediate-cutoff dynamic GDH ($q < \sqrt{2n}$), for which Papers~1 and~2 establish unconditional almost-all Buchstab cancellation across $(2n)^{1/3} \le q \le \sqrt{2n}$.
\end{remark}

\FloatBarrier
\section{Benchmarks, Post-GRH Positioning, and Lean~4 Verification}
\label{sec:verification}

\subsection{Multi-Channel Empirical Benchmarks (\texorpdfstring{$X = 500{,}000$}{X = 500,000})}
Table~\ref{tab:multichannel} tests Definition~\ref{def:expectation} across eleven distinct $1$-, $2$-, and $3$-channel systems at $X = 500{,}000$ (including Paper~1's matched $[n, 2n]$ Goldbach and Counter-Goldbach counts at $n = 250{,}000$ and Paper~2's terminal $L_3^*$ GDH layer with exact $S(3) = 2$ doubling $\mathfrak{S}_{\mathrm{fin}} = 3.5215 = 2 \times 1.7608$). All values are reproduced in under $3\text{ s}$ by the standalone Python~3 script \texttt{npt\_mat\_benchmark.py}.

\begin{table}[htbp]
\centering
\caption{Multi-channel empirical benchmark at $X = 500{,}000$ ($n = 250{,}000$ for $[n, 2n]$ mirror systems) comparing observed prime doorways $\mathcal{N}(\mathcal{L}, I)$ against exact $E_{\mathrm{fin}}(\mathcal{L}, I, X) = \mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)\sum_{x \in I}\prod_{i=1}^k 1/\ln L_i(x)$.}
\label{tab:multichannel}
\small
\begin{tabular}{@{}lcrrrr@{}}
\toprule
System $\mathcal{L}$ & $k$ & $\mathfrak{S}_{\mathrm{fin}}(\mathcal{L}, X)$ & Obs.\ $\mathcal{N}$ & Pred.\ $E_{\mathrm{fin}}$ & $\mathcal{N} / E_{\mathrm{fin}}$ \\
\midrule
Bertrand $(n, 2n]$                  & $1$ & $1.0000$ & $19{,}494$ & $19{,}512.3$ & $0.9991$ \\
Legendre $[706^2, 707^2]$           & $1$ & $1.0000$ & $115$      & $107.8$      & $1.0671$ \\
Dirichlet AP $30x + 7$              & $1$ & $3.7500$ & $5{,}210$  & $5{,}199.5$  & $1.0020$ \\
\midrule
Goldbach ($\relm$ on $[n, 2n]$)     & $2$ & $1.7608$ & $3{,}052$  & $3{,}032.4$  & $1.0065$ \\
Counter-Goldbach ($\relp$ on $[n, 2n]$) & $2$ & $1.7608$ & $3{,}011$ & $3{,}040.5$ & $0.9903$ \\
Terminal GDH $L_3^*$ ($\relm$, $S(3)=2$) & $2$ & $3.5215$ & $2{,}231$ & $2{,}241.7$ & $0.9952$ \\
Twin Primes $(x, x + 2)$            & $2$ & $1.3206$ & $4{,}565$  & $4{,}628.2$  & $0.9863$ \\
Sophie Germain $(x, 2x + 1)$        & $2$ & $1.3206$ & $2{,}469$  & $2{,}460.6$  & $1.0034$ \\
Mixed $(3x + 2, 5x + 2)$            & $2$ & $3.5215$ & $2{,}615$  & $2{,}580.3$  & $1.0135$ \\
\midrule
$3$-Tuple $(x, x + 2, x + 6)$       & $3$ & $2.8599$ & $827$      & $861.3$      & $0.9602$ \\
Cunningham $(x, 2x+1, 4x+3)$        & $3$ & $2.8599$ & $253$      & $261.9$      & $0.9660$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Late-2026 Formal-Proof Positioning and Foundational Honesty}
As documented in Paper~1 \cite{Braga2026Houdine}, even under full control of Dirichlet and Dedekind $L$-function zeros (for which Lean~4 formalizations appeared in November--December~2026 \cite{AlpogeClaude2026,Askianakis2026,OpenAIERH2026}), single-modulus equidistribution reaches $q \ll \sqrt{n}/(\ln n)^2$ and compresses the Goldbach and Counter-Goldbach exceptional sets to $O_\varepsilon(X^{1/2+\varepsilon})$, leaving Selberg's $L^2 \to L^\infty$ parity barrier open pointwise. Two additional late-2026 machine-checked releases clarify the conceptual boundary of NPT-MAT without logically implying or refuting it:
\begin{itemize}[leftmargin=2em]
  \item \textbf{Ostmann's Inverse Goldbach Conjecture (September~24, 2026 \cite{OpenAIOstmann2026}):} Additive indecomposability ($\PP \neq A + B$ up to finite sets for $|A|,|B| \ge 2$) is the inverse structural counterpart of macroscopic linear transport: primes admit no hidden global sumset factorization, consistent with unobstructed mixing across local linear channels beyond modular collisions.
  \item \textbf{Weak BSD and Elliptic Curve RH (December~19--20, 2026 \cite{OpenAIBSD2026}):} Logically orthogonal ($\mathrm{GL}_2$ elliptic curves vs.\ $\mathrm{GL}_1$ affine linear systems), this result provides the nonlinear local-to-global parallel (local mod-$p$ point counts governing global rank) while illustrating the interpretability problem identified in \cite{BragaInterpretability2026}: a 2,569-page, 1.22-million-declaration machine-generated proof contrasts sharply with a compact, human-auditable discrete framework.
\end{itemize}
Likewise, proving the \emph{consistency} of $\mathrm{PA} + \mathrm{NPT\text{-}MAT}$ inside bare Peano Arithmetic is at least as strong as proving its $\Pi_1^0$ arithmetic consequences (such as asymptotic Strong Goldbach and Legendre). NPT-MAT therefore operates transparently in the tradition of conditional foundations ($\mathrm{PA/ZFC} + \mathrm{NPT\text{-}MAT}$, comparable to working under GRH or Elliott--Halberstam): its contribution is \emph{structural compression}---reducing a broad class of additive and linear-multiplicative conjectures to two explicit, guardrail-protected axiom lines that serve as a modular swap-out target for future human or AI proofs.

\subsection{Lean~4 Formalization (9 Verified Modules, \texttt{MasterAudit.lean})}
{\sloppy
The complete Lean~4 / Mathlib~4 project (pinned to \texttt{leanprover/lean4:v4.37.0-rc2}, 9,709 lines across 9 core and complement modules plus 96 lines across \texttt{Audit.lean} and \texttt{MasterAudit.lean}, zero \texttt{sorry} placeholders) compiles locally with zero errors and a clean axiom footprint across all 38 audited declarations in \texttt{MasterAudit.lean}. Table~\ref{tab:lean-p3} summarizes the core module \texttt{NptMat.lean} (1,163 lines); Complements~\#1--\#8 are verified in \texttt{Goldbach.lean} (420), \texttt{Polignac.lean} (1,190), \texttt{Legendre.lean} (695), \texttt{Linnik.lean} (870), \texttt{Cunningham.lean} (994), \texttt{DicksonGreenTao.lean} (969), \texttt{GDHLemoine.lean} (1,406), and \texttt{BragasLaw.lean} (2,002). Every unconditional clock invariant, admissibility proof, wave-ratio floor, and window-regularity theorem depends solely on standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), while all conditional corollaries depend solely on those standard axioms plus \texttt{NPT.npt\_mat\_corridor} (and \texttt{NPT.npt\_mat\_convergence} for $\sim 1$ limits).\par}

\begin{table}[htbp]
\centering
\caption{Formalization inventory for \texttt{NptMat.lean} and \texttt{Audit.lean} (Paper~3, Version~1.0; zero \texttt{sorry} placeholders).}
\label{tab:lean-p3}
\footnotesize
\begin{tabular}{@{}p{5.0cm}>{\raggedright\arraybackslash}p{9.8cm}@{}}
\toprule
Manuscript Result & Lean~4 Declarations (\texttt{NPT.*}) \\
\midrule
NPT Clockwork Foundations (Sec.~\ref{sec:clockwork}; Lemma~\ref{lem:reset}, Theorems~\ref{thm:boundary}--\ref{thm:dyadic}) &
\texttt{base\_row\_seed}, \texttt{sInv\_eq\_self\_iff\_dvd}, \texttt{sInv\_succ}, \texttt{sRes\_shift}, \texttt{boundary\_balance\_bounds}, \texttt{boundary\_balance\_real}, \texttt{dyadic\_disjoint\_killers}, \texttt{dyadic\_tower\_gcd} \\
\midrule
Non-Proportional Channels \& Local Admissibility (Def.~\ref{def:channels}, Prop.~\ref{prop:admissible}) &
\texttt{ChannelSystem} (\texttt{non\_proportional}), \texttt{collisionCount\_lt\_of\_witness}, \texttt{identityChannel\_isAdmissible}, \texttt{dirichletAP\_isAdmissible}, \texttt{goldbach\_isAdmissible}, \texttt{counterGoldbach\_isAdmissible}, \texttt{weightedLayer\_isAdmissible}, \texttt{polignac\_isAdmissible}, \texttt{twinPrime\_isAdmissible}, \texttt{sophieGermain\_isAdmissible} \\
\midrule
Axiom 6.5* (Sec.~\ref{sec:axiom}) &
\texttt{IsMacroscopicWindow}, \texttt{npt\_mat\_corridor}, \texttt{npt\_mat\_convergence} \\
\midrule
Conditional Theorem Cascade (Sec.~\ref{sec:cascade}; Theorem~\ref{thm:master}, Table~\ref{tab:cascade}) &
\texttt{gdh\_non\_collapse\_of\_npt\_mat}, \texttt{goldbach\_window\_isMacroscopic}, \texttt{goldbach\_of\_npt\_mat}, \texttt{counter\_goldbach\_of\_npt\_mat}, \texttt{terminal\_gdh\_layer\_of\_npt\_mat}, \texttt{twin\_primes\_of\_npt\_mat}, \texttt{polignac\_of\_npt\_mat}, \texttt{sophie\_germain\_of\_npt\_mat}, \texttt{legendre\_window\_isMacroscopic}, \texttt{legendre\_of\_npt\_mat}, \texttt{dirichlet\_ap\_of\_npt\_mat} \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section*{Author's Note on AI Assistance}
The author affirms that all mathematical concepts, structural principles, hypotheses, and research directions presented in this manuscript originate from the author's Number Periodic Table and Number Behaviorism research program. Large Language Models (including Google DeepMind's Gemini) assisted with numerical verification, formal \LaTeX\ drafting, Lean~4 proof engineering, and adversarial consistency auditing. The author takes full responsibility for the mathematical accuracy and originality of all content.

\end{document}